\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{linkblue}{rgb}{0,0,0.53}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  bookmarksnumbered=true,pdftitle={Stable Sample Compression Schemes for VC Classes},
  pdfauthor={Steve Hanneke and Amirreza Shaeiri},
  pdfkeywords={Sample Compression Schemes, Stability, VC Dimension}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newcommand{\HH}{\mathcal H}
\newcommand{\AAc}{\mathcal A}
\newcommand{\CC}{\mathcal C}
\newcommand{\FF}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\VC}{\operatorname{VC}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\err}{\operatorname{err}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\dist}{\operatorname{dist}}
\title{Stable Sample Compression Schemes for VC Classes}
\author{Steve Hanneke\thanks{Department of Computer Science, Purdue University, USA.
Email: \texttt{steve.hanneke@gmail.com}}
\and Amirreza Shaeiri\thanks{Department of Computer Science, Purdue University, USA.
Email: \texttt{amirreza.shaeiri@gmail.com}}}
\date{December 2026}
\begin{document}
\hypersetup{pageanchor=false}
\begingroup
\renewcommand{\textasteriskcentered}{\ensuremath{\ast}}
\renewcommand{\textdagger}{\ensuremath{\dagger}}
\maketitle
\endgroup
\thispagestyle{empty}
\vspace{1.5em}
\begin{abstract}
A sample compression scheme is stable if deleting any of the examples it discards leaves the set of retained examples unchanged. We prove that every binary concept class of VC dimension $d$ admits a stable sample compression scheme of size $2^{O(d\,2^d)}$. The scheme retains an unordered set of labeled examples and uses no side information. This answers a question of Wu (2026), who showed that stable compression can require exponentially many examples in $d$. Thus finite VC dimension is necessary and sufficient for the existence of a stable scheme of bounded size. We also give a bound in terms of the dual VC dimension $d^*$. In particular, for $d^*=O(d)$ we obtain a bound of $2^{O(d^2\log(2d))}$.

\medskip
\noindent\textbf{Keywords:} Sample Compression Schemes, Stability, VC Dimension
\end{abstract}

\clearpage
\hypersetup{pageanchor=true}
\setcounter{page}{1}
\section{Introduction}

Consider a finite sample labeled by a threshold on the real line. All the negative points lie to the left of all the positive points. To recover the labels, it suffices to remember the leftmost positive point. Given this point, we label it and everything to its right positive. If there is no positive point, we remember nothing and label the whole line negative.

There is a second way to do this. We can remember the rightmost negative point and label it and everything to its left negative, with a similar convention if there are no negative points. Both rules have a useful property. Once we have decided which point to keep, we can delete any of the other points and apply the rule again. We will keep the same point.

What happens if we use both rules? When both labels occur, use the first rule for samples of odd size and the second for samples of even size. Otherwise use the first rule. We can still recover all the labels, since the label of the retained point tells us which rule was used. But now consider the sample
\[
                          (0,0),\quad (1,1),\quad (2,1).
\]
We keep $(1,1)$. If we delete $(2,1)$ and apply the rule again, we keep $(0,0)$. Even the prediction at every point of the open interval $(0,1)$ changes.

Sample compression, introduced by Littlestone and Warmuth~\cite{LW}, asks how much of a labeled sample one has to keep in order to recover all its labels. The additional requirement illustrated by the first two rules is called \emph{stability}~\cite{BHMZ,HK}. In this paper we ask which concept classes admit stable compression.

One motivation comes from learning. Draw $n+1$ points independently from the same distribution, label them by a concept in the class, and leave out a uniformly chosen index. If a stable scheme makes a mistake on the omitted example, that example must have been retained on the full sample. Otherwise the reconstruction would be unchanged and would label the example correctly. Also, the omitted example must occur only once, since another occurrence would still be present. Thus a stable scheme retaining at most $k$ examples has expected error at most $k/(n+1)$ after training on $n$ examples. With probability at least $1-\delta$ its error is $O((k+\log(1/\delta))/n)$~\cite{BHMZ,HK}. These probabilistic statements presuppose measurability. Our result is purely combinatorial.

Moran and Yehudayoff~\cite{MY} proved that every class of finite Vapnik--Chervonenkis (VC) dimension admits a compression scheme of bounded size. Could we make such a scheme stable simply by fixing an order on the possible messages and using the first available one whose reconstruction fits the sample? An earlier message may have been ruled out by just one example. If we discard that example, the earlier message may become the first one that fits. We could keep an example ruling out each earlier message, but how many examples would we then have to keep?

Recent lower bounds show that stability can be expensive. Benevides et al.~\cite{BCIM} and Hanneke and Shaeiri~\cite{HS} proved quadratic lower bounds in the VC dimension. Wu~\cite{Wu} proved an exponential lower bound, even for classes admitting ordinary compression of linear size. This led him to ask the following question.
\begin{center}
\begin{minipage}{.89\linewidth}
\centering\itshape
Is there a function $f$ such that every finite binary concept class of VC dimension $d$ admits a stable sample compression scheme of size at most $f(d)$?
\end{minipage}
\end{center}
We answer this question affirmatively. One may take $f(d)=2^{O(d\,2^d)}$. The bound holds on arbitrary domains, with stability of the retained set itself and no auxiliary bits.

\newpage
\subsection{Main Result}

Let $\HH\subseteq\{0,1\}^X$ be a nonempty concept class. A \emph{sample} is a finite set $S\subseteq X\times\{0,1\}$. It is \emph{realizable} if there is an $h\in\HH$ such that $h(x)=y$ for every $(x,y)\in S$. We then say that $h$ is consistent with $S$. A finite set of points is \emph{shattered} by $\HH$ if every labeling of the set is realizable. The VC dimension $\VC(\HH)$ is the supremum of the sizes of shattered sets.

A \emph{labeled sample compression scheme} of size $k$, without side information, consists of a compression map $\kappa$ and a reconstruction map $\psi$. Given a realizable sample $S$, the former selects a subset $\kappa(S)\subseteq S$ of at most $k$ examples. From this subset alone the latter produces a function $\psi(\kappa(S))\colon X\to\{0,1\}$ consistent with $S$. The reconstructed function need not belong to $\HH$. We call the scheme \emph{stable} if
\begin{equation}\label{eq:stability}
       \kappa(S)\subseteq S'\subseteq S \quad\Longrightarrow\quad
       \kappa(S')=\kappa(S).
\end{equation}
This is the stronger of two commonly used notions of stability. For realizable samples, the weaker one asks only that $\psi(\kappa(S'))=\psi(\kappa(S))$ under the same hypothesis.

\begin{theorem}\label{thm:main}
Let $\HH\subseteq\{0,1\}^X$ have finite VC dimension $d\ge1$. There is a deterministic labeled sample compression scheme for $\HH$ satisfying~\eqref{eq:stability} such that, for every realizable sample $S$,
\[
                              |\kappa(S)|\le 2^{O(d\,2^d)} .
\]
The message is the unordered set $\kappa(S)$. No side information is used.
\end{theorem}

There is no restriction on the cardinality of the domain or of the class. For $d=0$, the empty message suffices. Conversely, on a shattered set of size $n$, a scheme of size $k$ needs a different message for each of the $2^n$ labelings. There are at most $\sum_{j=0}^k 2^j\binom nj$ messages, a polynomial in $n$ for fixed $k$. Thus finite VC dimension is necessary and sufficient for stable compression of finite size.

We prove a more precise bound. Write $d^*$ for the VC dimension of the \emph{dual class}, consisting of the functions $h\mapsto h(x)$ on $\HH$, one for each $x\in X$. All logarithms are to base two unless denoted by $\ln$. With $v=d^*+1$ and $u_+=\max\{u,0\}$, our bound is
\begin{equation}\label{eq:dual}
       2^{O(v\lambda)},\qquad
       \lambda=d+(d-\log v)_+\log(2d).
\end{equation}
For example, when $d^*=O(d)$ this gives $2^{O(d^2\log(2d))}$. In general, $v\le 2^{d+1}$~\cite{Assouad}. Indeed, if the dual class shattered $2^{d+1}$ concepts, we could index them by the binary strings of length $d+1$ and choose $d+1$ points reading the successive bits. These points would be shattered by $\HH$. Since $t2^{-t}$ is bounded for $t\ge0$, we obtain $v\lambda=O(d2^d)$.

\subsection{Related Work}\label{sec:related}

For ordinary compression, the upper bound of Moran and Yehudayoff~\cite{MY} was $2^{O(d)}$. Cai et al.~\cite{Cai} brought it down to $O(d^2\log^2(2d))$. A quadratic bound is now known both for labeled compression~\cite{HLquad,Huang,Li} and for unlabeled compression~\cite{Huang}, where one retains the points without their labels. The conjecture that $O(d)$ suffices~\cite{FW,Warmuth} remains open.

Bousquet et al.~\cite{BHMZ} studied stability in the form~\eqref{eq:stability}, and Hanneke and Kontorovich~\cite{HK} studied stability of the reconstructed predictor. An elementary stable scheme uses an online learner. If the Littlestone dimension is $\ell<\infty$, some deterministic learner makes at most $\ell$ mistakes on realizable sequences~\cite{Littlestone}. Repeatedly present the first example, in a fixed order, on which the learner errs. Removing any examples never presented preserves the sequence of mistakes. Thus the retained set of at most $\ell$ examples suffices to repeat the procedure and recover the final hypothesis.

For finite classes, Huang and Lu~\cite{HL} obtained stable schemes of size $O(d\log^2(2+(\log|\HH|)/d))$. Zhou, Rong and Lin~\cite{ZRL} proved a bound of $O(d\log^2(2+\ell/d))$ for classes of finite Littlestone dimension. Even the class of thresholds on the line has infinite Littlestone dimension. Theorem~\ref{thm:main} dispenses with this parameter.

Wu~\cite[Theorem~1]{Wu} proved a lower bound of $\Omega(2^{d/2}/d^{1/4})$ even for stability of the predictor and with side information. His class consists of thresholds on the individual coordinates of a finite grid. Yan and Gan~\cite{YG} answered the first question in~\cite[Section~6]{Wu} by giving a stable scheme of size $O(M^{5/7})$ for unions of $M$ chains, including these grids with $M$ coordinates. Theorem~\ref{thm:main} answers the second. Whether $2^{\mathrm{poly}(d)}$ suffices in general remains open.

A scheme is \emph{proper} if its reconstruction belongs to $\HH$. Without stability, the optimal worst-case size of proper compression, counting retained examples and auxiliary bits, is $2^{\Theta(d)}$~\cite{Chernikov,HSproper}. With stability, no bound exists even for $d=1$~\cite{BHMZ,HSproper}. Consider the indicators of single points in an $n$-point set. Let $S_x$ contain all points except $x$, labeled zero. A proper scheme must reconstruct the indicator of $x$. For $x\ne y$ it must retain $y$ on $S_x$ or $x$ on $S_y$, or else it would have to reconstruct both indicators on $S_x\cap S_y$. Counting pairs gives a lower bound of $(n-1)/2$. With unrestricted reconstruction we can simply keep the positive example if one occurs and return the all-zero function otherwise.

\section{Proof of the Main Theorem}\label{sec:proof}

First suppose that $X$ is finite. View $\HH$ as a table with concepts for rows and points for columns. The sample reveals some entries of one row. As we have just seen, stably specifying a row agreeing with these entries can be too much to ask. Instead we shall specify a weighted vote of rows.

Partition the rows according to their restrictions to a small set $T$ of columns. Imagine a distribution on the rows that gives the right label to each example with probability at least $7/8$. We are told the probability of each part, but nothing about the distribution \emph{within} the parts. Can we select one row from each part so that their weighted majority fits the sample, and certify the selection with a few examples?

If within each part all the rows agree on the sample, any choice works. What can we gain from a disagreement? Suppose we have two distributions, both making few errors and giving the same probabilities to the parts. Draw a part according to these probabilities and then draw two rows independently in it, one from each distribution. If they disagree with appreciable probability at a point $x$, add $x$ to $T$ and use a mixture of the two distributions to assign probabilities to the new parts. Each such split increases the entropy of the partition. Yet the VC dimension bounds the number of parts, and hence the entropy.

Two difficulties arise. We may need several different points to see disagreements in different parts. More importantly, our choice of these points must be stable. Even the rule that takes the first point at which two good distributions disagree can be unstable. When examples are deleted, a distribution that previously made too many errors may qualify, revealing a disagreement at an earlier point.

We describe one round in Section~\ref{sec:round} and show in Section~\ref{sec:entropy} why the procedure must terminate. Sections~\ref{sec:disagreement} and~\ref{sec:segments} reduce the problem of finding a disagreement stably to a sampling question. A simple answer already gives a bound depending only on $d$. Section~\ref{sec:sampling} gives a first quantitative estimate. The last three subsections sharpen it to give~\eqref{eq:dual}.

\subsection{One Round}\label{sec:round}

Fix orders on all the finite sets from which we shall make choices. In particular, when we take the first tuple of examples with a given property, we use an order fixed on tuples from the entire domain. Tuples may have repetitions.

We say that a procedure \emph{marks} a set of examples if, on every subsample containing these examples, it gives the same answer and marks exactly the same set. For instance, we can mark the first example at which a fixed predictor makes a mistake. If there is no mistake we mark nothing. Several such procedures may be applied in succession, each using the answers of the preceding ones. Marking the union then preserves all the answers, as is seen by induction. Marking a tuple means keeping just the set of its distinct labeled entries.

The nonempty parts of the partition induced by $T\subseteq X$ will be called \emph{cells}. Denote them by $C_1,\ldots,C_n$, and let $p=(p_1,\ldots,p_n)$ be a probability vector. A distribution $\mu$ on $\HH$ has \emph{cell probabilities} $p$ if $\mu(C_i)=p_i$ for all $i$. Write $\mu_i$ for its conditional distribution in $C_i$, chosen arbitrarily when $p_i=0$. For an example $e=(x,y)$, put
\[
     \ell_e(h)=\ind\{h(x)\ne y\},\qquad
     \err_e(\mu)=\EE_{h\sim\mu}\ell_e(h).
\]
A subscript which is a tuple or a distribution of examples denotes the corresponding average. We call $\mu$ a \emph{witness at error $a$} if it has the prescribed cell probabilities and $\err_e(\mu)\le a$ for every $e\in S$.

For $B\subseteq X$ and two distributions $\mu,\nu$ with the same cell probabilities, define
\[
   \Delta_B(\mu,\nu)=
   \sum_{i=1}^n p_i\Pr_{h\sim\mu_i,\,h'\sim\nu_i}
                           \{h|_B\ne h'|_B\}.
\]
That is, we first draw $i$ according to $p$ and then draw two rows independently in $C_i$. We allow $\mu=\nu$.

Choose a sufficiently large absolute integer $C$ and put
\[
             D=Cd,\qquad \rho=D^{-1},\qquad k=D^{16},
             \qquad \eps=D^{-40}.
\]
The particular powers are unimportant. We will use $k$ examples at a time to estimate errors, and $\eps$ will be small even after summing over $k^2$ examples. We assume $S$ is nonempty and mark its first example. The empty sample is handled separately.

\begin{lemma}[One round]\label{lem:round}
Suppose $|T|\le k^5$, $0\le a\le 1/8$, and there is a witness at error $a$. Given $T,p,a$ and $S$, one can mark at most $2^{O(v\lambda)}$ examples and either
\begin{enumerate}
\item[\textup{(i)}] return a function consistent with $S$, or
\item[\textup{(ii)}] return a set $B$ of at most $k^2$ points and a number $\xi\ge\eps/2$ such that there are witnesses $\mu,\nu$ at errors $a$ and $a+16\rho\xi$, respectively, with
\[
                              \Delta_B(\mu,\nu)\ge\xi .
\]
\end{enumerate}
\end{lemma}

Notice that in (ii) we need to specify only $B$ and $\xi$. In particular, the witnesses themselves need not be preserved when examples are deleted. The factor $\rho$ in the error allowance is useful. Giving the second witness weight $\rho$ in a mixture costs us only $16\rho^2\xi$ in error, while the entropy increases by at least $\rho\xi\log(1/\rho)$.

\subsection{Why the Procedure Terminates}\label{sec:entropy}

We will use the following elementary consequence of the VC inequality. For a binary class of VC dimension at most $b\ge1$, the expected maximum absolute difference between a true mean and its empirical mean on $r$ independent draws is at most
\begin{equation}\label{eq:vc}
                  2\sqrt{\frac{2\ln(2(1+r)^b)}{r}} .
\end{equation}
Indeed, introducing an independent sample and randomly interchanging the two observations in each pair bounds the expectation by twice the expected maximum absolute average with independent random signs. Conditional on the sample there are at most $(1+r)^b$ distinct binary strings by the Sauer--Shelah--Perles lemma~\cite{Sauer,Shelah,VC}. Applying the exponential moment bound to these strings and their negatives gives~\eqref{eq:vc}. In particular, the estimate applies to the losses $(x,y)\mapsto\ell_{(x,y)}(h)$, since flipping the bits prescribed by the labels leaves the number of strings unchanged.

For $b=d$ the bounds in~\eqref{eq:vc} with $r=k$ and $r=k^6$ are at most $D^{-6}$ and $\rho^2\eps$, respectively. We repeatedly use the following consequence. Let $\mathcal M$ be a nonempty compact convex set of distributions on $\HH$. Suppose that for each $F\in S^r$ there is some $\mu\in\mathcal M$ with $\err_F(\mu)\le c$. Then there is a \emph{single} $\mu\in\mathcal M$ with
\begin{equation}\label{eq:tuple}
           \err_e(\mu)\le c+\gamma \qquad(e\in S),
\end{equation}
where $\gamma$ is the bound in~\eqref{eq:vc} for $b=d$. For any distribution on $S$, some tuple approximates all the row losses to within $\gamma$, hence also all their averages under distributions on rows. The assertion follows by minimax, playing distributions in $\mathcal M$ against distributions on $S$. We use the minimax theorem for continuous convex-concave functions on compact convex sets~\cite{Sion}.

\lead{Choosing the cell probabilities}
After adding points to $T$, we will know that good probabilities exist for the new cells. The following lemma lets us choose them stably.

\begin{lemma}\label{lem:weights}
Let $\CC$ be a fixed compact convex set of probability vectors on $n$ cells. Suppose some vector in $\CC$ admits a witness at error $c$. One can choose a vector in $\CC$ admitting a witness at error $c+\rho^2\eps$ by marking at most $nk^6$ examples.
\end{lemma}

\begin{proof}
For every $F\in S^{k^6}$ impose on $p\in\CC$ the linear inequality
\begin{equation}\label{eq:weight}
                     \sum_i p_i\min_{h\in C_i}\ell_F(h)\le c .
\end{equation}
A vector with a witness at error $c$ satisfies every inequality. Conversely, the left side is the least error on $F$ of any distribution with cell probabilities $p$. Thus every feasible vector has the desired witness by~\eqref{eq:tuple}.

Take the feasible vector of least Euclidean norm. It is unique by strict convexity. At most $n$ inequalities suffice to determine it. Indeed, intersect $\CC$ with the open ball about the origin of radius equal to this minimum norm. This convex set and the halfspaces in~\eqref{eq:weight} have empty intersection. By Helly's theorem some $n+1$ or fewer of the sets already have empty intersection, and the halfspaces alone have a common point.

Mark the first collection of at most $n$ tuples determining the minimum. On deletion the old vector remains feasible, and the retained inequalities certify its optimality. No earlier collection can appear, since every surviving tuple was available before.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:round}]
Initially $T=\varnothing$, there is just one cell of probability one, and $a=0$. A point mass on any consistent concept is a witness. Apply Lemma~\ref{lem:round} repeatedly. Stop when it returns a consistent function. In any other round add $B$ to $T$. We explain how to pass to probabilities $p'$ on the refined cells.

Consider the distribution $(1-\rho)\mu+\rho\nu$ from (ii). It has error at most $a+16\rho^2\xi$ on each example. How much does the entropy of the cell probabilities increase? Within a cell, draw $h$ and $h'$ independently from $\mu_i$ and $\nu_i$. Toss a coin of bias $\rho$ to choose between their restrictions to $B$, choosing the second with probability $\rho$. Even if we are told both rows, the answer still has the entropy of the coin whenever the restrictions differ. Thus, by the chain rule and the fact that conditioning reduces entropy, the new cell probabilities under the mixture have entropy at least
\begin{equation}\label{eq:gain}
       H(p)+\Delta_B(\mu,\nu) H_2(\rho)
       \ \ge\ H(p)+\rho\xi\log D ,
\end{equation}
where $H$ denotes entropy in bits and $H_2$ binary entropy.

Require the new probabilities to sum to the old ones in each old cell and to have entropy at least $H(p)+\rho\xi\log D$. These constraints define a compact convex set, by concavity of entropy. The mixture shows that we may apply Lemma~\ref{lem:weights} with $c=a+16\rho^2\xi$. Choose $p'$ accordingly and set $a'=a+18\rho^2\xi$. Since $\eps\le2\xi$, a witness at this error exists. In particular,
\begin{equation}\label{eq:charge}
  H(p')-H(p)\ge\tfrac12 D^{-41}\log D,\qquad
  a'-a\le\frac{18}{D\log D}\bigl(H(p')-H(p)\bigr).
\end{equation}

After $j$ refinements at most $jk^2$ points determine all the cells. By the Sauer--Shelah--Perles lemma and~\eqref{eq:charge}, the current vector $p_j$ satisfies
\[
        \tfrac j2 D^{-41}\log D\ \le\ H(p_j)
                   \ \le\ d\log(1+jk^2).
\]
These inequalities are incompatible at $j=k^3=D^{48}$. Until then $|T|\le k^5$, and summing the second inequality in~\eqref{eq:charge} gives
\[
        a_j\le\frac{18d\log(1+k^5)}{D\log D}
             \le\frac{18\cdot81}{C}<\frac18.
\]
This also bounds the error immediately after any proposed first crossing of $1/8$. Hence the procedure must return a consistent function.

There are at most $(1+k^5)^d$ cells. Their number, and every polynomial in $D$, are at most $2^{O(v\lambda)}$. Indeed $d\log D=O(v\lambda)$, by considering $v\ge\log(2d)$ and $v<\log(2d)$ separately. The union of all marks therefore has the asserted size. Use this union as $\kappa(S)$. Rerunning the procedure on any subsample containing it preserves each successive choice and all the marks. This proves~\eqref{eq:stability} and gives the reconstruction map by rerunning the procedure on $\kappa(S)$ itself. For the empty sample keep nothing and return a fixed function.

\lead{Arbitrary domains}
To remove the finiteness assumption, we use compactness. For each realizable finite $S$ introduce a variable taking values among subsets of $S$ of the asserted size or smaller. For each possible message and each $x\in X$ introduce one bit for its reconstruction at $x$. Impose consistency and~\eqref{eq:stability}. Each condition involves only finitely many finite-valued variables. Any finite collection of conditions can be met by restricting $\HH$ to the finitely many points involved and using the finite result with the original upper bounds $d$ and $v$. Compactness of the product of the finite discrete spaces gives a simultaneous solution.
\end{proof}

\newpage
\subsection{Finding a Disagreement}\label{sec:disagreement}

Fix a witness $\mu$ at error $a$. We shall use it only in the proof. First try to split the cells at a single point $x$. What could prevent us from finding a disagreement there? Perhaps one prediction per cell suffices to describe, up to a small error, what every good witness predicts at $x$. We look for a short certificate that this is so.

Say that a row $h\in C_i$ \emph{matches} a pair $(x,z)\in X\times\{0,1\}^n$ if $h(x)=z_i$. For a distribution $\nu$ with cell probabilities $p$, write
\[
      m_\nu(x,z)=\sum_i p_i\Pr_{h\sim\nu_i}\{h(x)\ne z_i\}.
\]
The bit $z_i$ is the proposed prediction in cell $i$. It need not be the sample label at $x$.

\lead{Certifying a point}
For $e=(x,y)\in S$, $b\in\{0,1\}^n$ and $G\in S^{k^6}$, call $(e,b,G)$ a \emph{certificate} for $e$ if for every distribution $\nu$ with cell probabilities $p$,
\begin{equation}\label{eq:cert}
           \err_G(\nu)\le a+\rho\eps
                      \quad\Longrightarrow\quad m_\nu(x,b)<\eps .
\end{equation}
Call $e$ certified if it has a certificate. Since~\eqref{eq:cert} can be checked from $T,p,a,e,b,G$ alone, deleting examples can remove certificates but cannot create them.

Suppose $e$ is uncertified. Take $b_i$ to be a most likely value of $h(x)$ under $\mu_i$. For every $G\in S^{k^6}$, some distribution $\nu$ with cell probabilities $p$ has $m_\nu(x,b)\ge\eps$ and $\err_G(\nu)\le a+\rho\eps$. The prescribed cell probabilities and the mismatch lower bound define a compact convex set. By~\eqref{eq:tuple}, it contains a witness $\nu$ at error $a+2\rho\eps$. Whenever a draw from $\nu_i$ differs from $b_i$, an independent draw from $\mu_i$ agrees with $b_i$ with probability at least $1/2$. Hence
\[
                  \Delta_{\{x\}}(\mu,\nu)\ge\eps/2 .
\]
This gives (ii) of Lemma~\ref{lem:round} with $B=\{x\}$ and $\xi=\eps/2$.

Why not take the first uncertified example? An earlier example might lose its certificate. Keeping a certificate for every preceding example could cost the whole sample. We will arrange to search for an uncertified example only in a tuple of length $k$.

\lead{A short list of words}
We first reduce the number of words we need to consider. Give words the distance $\dist_p(b,b')=\sum_i p_i|b_i-b'_i|$. Start with an empty list $\ZZ$. Repeatedly take the first certificate $(e,b,G)$ whose word is at distance greater than $4\eps$ from all words on the list. Append $b$ to $\ZZ$ and mark $e,G$. At termination assign each certificate to the first word on the list within $4\eps$ of its own. The marks preserve the list and the assignments of surviving certificates.

Let $\AAc$ be the set of pairs $(x,z)$ arising from these assignments, where $x$ is the point of the certified example and $z$ the assigned word. By~\eqref{eq:cert} and the triangle inequality,
\begin{equation}\label{eq:match}
                       m_\mu(x,z)\le5\eps\qquad ((x,z)\in\AAc).
\end{equation}
If we preserve the list, $\AAc$ can only shrink. To preserve a pair, mark the example and the tuple of the first certificate giving that pair.

How many words did we keep? Write $N=|\ZZ|$. The evaluations at any two selected points disagree under $\mu$ with probability greater than $2\eps$, since their original words were more than $4\eps$ apart. For $N\ge2$, a union bound shows that $s=\lceil2\eps^{-1}\ln(2N)\rceil$ independent draws from $\mu$ distinguish them all with positive probability. If $s<v$ then $N\le2^s$. Otherwise the dual trace bound gives $N\le(\mathrm e s/v)^v$. Thus $w=(2N)^{1/v}$ satisfies $w\le20\eps^{-1}\ln w$ in the latter case. Using $\ln w\le\sqrt w$, in either case
\begin{equation}\label{eq:words}
                       \log(2+|\ZZ|)\le 200v\log D .
\end{equation}

\par\ifdim\pagetotal>.90\textheight\newpage\fi
\lead{Choosing one row per cell}
Order the rows of each cell once and for all. Given a list $A$ of pairs $(x,z)$, take in cell $C_i$ the first row matching all the pairs in $A$. If there is no such row, take the last row of the cell. Write $P_i(A)$ for the initial segment ending with the chosen row. Thus every row strictly before the chosen one misses at least one pair in $A$.

We shall vote with the last row of each segment. Why keep track of the earlier rows? Suppose the vote makes a mistake but a distribution on the segments with cell probabilities $p$ usually predicts correctly there. It must put appreciable mass on rows strictly before the voting row. Each misses some pair in $A$, whereas a draw from $\mu$ usually matches all of $A$. Thus the points in $A$ give us a disagreement. We need the segments to contain enough good rows.

\begin{lemma}[Initial segments]\label{lem:segments}
Suppose $\AAc\subseteq X\times\ZZ$ satisfies~\eqref{eq:match} for some distribution $\mu$ with cell probabilities $p$, and~\eqref{eq:words} holds. Assume $|T|\le k^5$. One can mark at most $2^{O(v\lambda)}$ pairs of $\AAc$ and choose a list $A$ of at most $k^2$ marked pairs with the following property.

For every $L\in\AAc^k$, except in cells of total probability at most $1/16$, some row in $P_i(A)$ matches at least a $1-\rho$ fraction of $L$. The row may depend on $L$ and on $i$.
\end{lemma}

Here the list $A$ and the marked pairs must be unchanged on every subfamily containing the marks. We first show how this lemma confines our search for an uncertified example to a small set.

\begin{proof}[Proof of Lemma~\ref{lem:round} assuming Lemma~\ref{lem:segments}]
Apply Lemma~\ref{lem:segments} to $\AAc$ as constructed above. Mark a certificate for each marked pair. Let $h_i$ be the last row of $P_i=P_i(A)$. If the vote of the $h_i$ with weights $p_i$ fits $S$, return it. Otherwise mark its first mistake. Break ties in favor of zero throughout.

Can the segments support a good distribution? For each $F\in S^k$ ask whether some distribution $\nu$ with cell probabilities $p$ satisfies
\begin{equation}\label{eq:test}
          \nu\Bigl(\HH\setminus\bigcup_i P_i\Bigr)\le 1/8,
                   \qquad \err_F(\nu)\le a+\rho .
\end{equation}
Every tuple of certified examples passes this test. Indeed, choose one assigned pair per entry to form $L\in\AAc^k$. Draw a row according to $\mu$. It matches all of $L$ except with probability at most $5k\eps$. In all but $1/16$ of the cell mass, some row of the initial segment matches at least a $1-\rho$ fraction of $L$. If both conditions hold, replace the draw by such a row of the same cell. Otherwise leave it alone. At most a $\rho$ fraction of the predictions on $F$ change, and the mass outside the segments is at most $5k\eps+1/16<1/8$.

If some tuple fails, mark the first failing $F$. Take its first uncertified example and mark the first certificate of each preceding entry. The test~\eqref{eq:test} depends only on $F$ and the already fixed data. Hence the first failure persists. Its first uncertified example also persists, since we kept the earlier certificates and no new one can appear. This gives (ii) as above.

If all tuples pass, apply~\eqref{eq:tuple} with the first constraint of~\eqref{eq:test} and fixed cell probabilities. We obtain a witness $\nu$ at error $a+2\rho$ with mass at most $1/8$ outside the segments.

On the marked mistake the cells in which $h_i$ errs have probability at least $1/2$. A draw from $\nu$ in such a cell which lies in $P_i$ and predicts correctly must come strictly before $h_i$. This happens with probability at least $1/2-1/8-(a+2\rho)$.
Each such row misses a pair in $A$. A draw from $\mu$ matches all of $A$ except with probability at most $5k^2\eps$. Draw the two rows in the same cell and let $B$ be the points of $A$. Then
\[
           \Delta_B(\mu,\nu)\ge
                 \tfrac12-\tfrac18-(a+2\rho)-5k^2\eps\ge\tfrac18 .
\]
This gives (ii) with $\xi=1/8$. Each marked pair costs at most $1+k^6$ examples. All other marks cost at most $(1+k^6)(|\ZZ|+k)+1$, also within the stated bound.
\end{proof}

\subsection{Choosing the Initial Segments}\label{sec:segments}

We turn to Lemma~\ref{lem:segments}. The list $A$ must be short, since we may use its points to refine the partition. Our choice of $A$ must also be stable. We separate these requirements. First we choose a short list from a family of pairs, allowing ourselves to remember the entire family. We then show how to select a small enough subfamily to remember.

Put $\eta=D^{-6}$. For a pair $u=(x,z)$ write $m_h(u)=\ind\{h(x)\ne z_i\}$ when $h\in C_i$, so that $m_\nu(u)$ is its expectation under $\nu$.

\begin{lemma}\label{lem:short}
For every nonempty $\PP\subseteq\AAc$ there is a list $A\in\PP^{k^2}$ and a distribution $\nu$ with cell probabilities $p$, supported on $\bigcup_i P_i(A)$, such that
\begin{equation}\label{eq:pool}
                         m_\nu(u)\le3\eta \qquad(u\in\PP).
\end{equation}
\end{lemma}

\begin{proof}
For $U\in\PP^k$ let $h_i(U)$ be the first row in $C_i$ matching $U$ exactly. If there is none, use the \emph{first} row of the cell as a default for this auxiliary choice. The cells with no match have total probability at most $5k\eps$, by applying~\eqref{eq:match} to the entries of $U$.

Fix any distribution $\pi$ on $\PP$. For $k$ independent draws $U$ from $\pi$, we have
\[
   \EE_U\sum_i p_i\max_{h\in C_i}
       \left|\EE_{u\sim U}m_h(u)-\EE_{u\sim\pi}m_h(u)\right|\le\eta ,
\]
where $u\sim U$ denotes a uniform entry. Indeed, in each cell the prescribed bits simply flip some columns of the table, so we may apply~\eqref{eq:vc} in each cell and average. Choose a tuple attaining this bound. Since $h_i(U)$ matches all of $U$ whenever a match exists,
\[
                      \sum_i p_i\EE_{u\sim\pi}m_{h_i(U)}(u)
                         \le \eta+5k\eps .
\]
By minimax there is a distribution on $U$ for which
$\sum_i p_i\EE_U m_{h_i(U)}(u)\le\eta+5k\eps$ for each $u\in\PP$.

It remains to find one list defining initial segments that contain most of these rows. Draw $k+1$ independent tuples from this distribution. Concatenate the first $k$ to form $A$, and call the last tuple $U$. If $h_i(U)$ lies beyond the end of $P_i(A)$, its rank must be strictly larger than the ranks of all the first $k$ choices in that cell. Indeed, a row matching $A$ matches each of its constituent tuples, and if no row matches $A$ the segment is the entire cell. By symmetry the probability that the last draw is the unique maximum is at most $1/(k+1)$.

Averaging over cells and then fixing $A$, we obtain
\[
                     \sum_i p_i\Pr_U\{h_i(U)\notin P_i(A)\}
                         \le 1/(k+1).
\]
Draw $i$ according to $p$ and independently draw $U$. Whenever $h_i(U)$ lies outside $P_i(A)$, replace it by the first row of the cell. The resulting distribution $\nu$ satisfies~\eqref{eq:pool}, since $\eta+5k\eps+1/(k+1)\le3\eta$.
\end{proof}

In particular, if we could remember $\AAc$ in its entirety, we could use $\PP=\AAc$. For any list $L\in\AAc^k$, the average mismatch under $\nu$ would be at most $3\eta$. The cells in which every row of the initial segment misses more than a $\rho$ fraction of $L$ would have probability at most $3\eta/\rho$. Our task is to obtain a similar conclusion for \emph{all} lists by retaining only a few of them.

\par\ifdim\pagetotal>.82\textheight\newpage\fi
\lead{Selecting lists}
For a list $L\in\AAc^k$, let $r_i(L)$ be the rank of the first row of $C_i$ matching at least a $1-\rho$ fraction of $L$. If no such row exists set $r_i(L)=+\infty$. If there were just one cell, we could keep a list of largest rank. Why not keep one such list for each cell? For each retained list the initial segments might still be too short in a few cells. Each cell might be exceptional for its own list. We therefore seek a \emph{single} retained list whose first good row comes at least as late as that of the given list in many of the offending cells.

\begin{lemma}[Selection under several orders]\label{lem:orders}
Fix $m\ge1$ linear orders on a finite set $E$. For every $F\subseteq E$ one can select $R(F)\subseteq F$ of size at most $2^m$ so that
\[
  R(F)\subseteq F'\subseteq F\quad\Longrightarrow\quad R(F')=R(F).
\]
For each $x\in F$ there is a $y\in R(F)$ that ranks at least as high as $x$ in at least $m/4$ of the orders.
\end{lemma}

\begin{proof}
We use a symmetric zero-sum game. We want a mixed strategy with small support whose choice survives deletions. We first represent the comparisons by a skew-symmetric matrix of small rank. We may assume $E$ is nonempty. Let $R_i(x)\in\{1,\ldots,|E|\}$ be the rank of $x$ in the $i$th order on all of $E$, with larger ranks preferred. With $z_i(x)=4^{R_i(x)}$, put
\[
   W_{xy}=\sum_{i=1}^m (z_i(x)-z_i(y))
                            \prod_{j\ne i}(z_j(x)+z_j(y)).
\]
If $x$ beats $y$ in more than $3m/4$ orders then $W_{xy}>0$. To see this, divide by $\prod_j(z_j(x)+z_j(y))$. Each win contributes at least $3/5$ and each loss at least $-1$.

Let $a_x$ be the vector of the $2^m$ square-free monomials in the $z_i(x)$, including the constant one. Expanding the products gives $W_{xy}=a_x^\top B a_y$, where $B$ is skew-symmetric. Indeed, in row $I\subseteq[m]$ of $B$ the only possibly nonzero entry is $B_{I,I^c}=2|I|-m$.

A game can have many optimal strategies, and deleting unused strategies can introduce more. To make a stable choice, we add a small quadratic term. For $F\ne\varnothing$, put $K=\conv\{a_x:x\in F\}$. Fix a number $\delta>0$ so small that $2\delta\max_{x\in E}\|a_x\|^2<1$. This choice is made once on $E$. There is a unique $u\in K$ such that
\begin{equation}\label{eq:game}
                (w-u)^\top(Bu-\delta u)\le 0 \qquad(w\in K).
\end{equation}
Indeed, the expression on the left is strictly convex in $u$ and affine in $w$, since $u^\top Bu=0$. For each $u$, taking $w=u$ shows that the maximum over $w$ is nonnegative. For each $w$, taking $u=w$ shows that the minimum over $u$ is nonpositive. By minimax the common value is zero. The minimizer is unique since the maximum is $\delta\|u\|^2$ plus a convex function.

All $a_x$ have first coordinate one. By Carath\'eodory's theorem, $u$ is in the convex hull of at most $2^m$ of them. Take the first such subset as $R(F)$. If we keep this subset and delete other elements of $F$, then $u$ still belongs to the smaller hull and~\eqref{eq:game} continues to hold there. Uniqueness preserves $u$ and hence the first such subset.

Finally, for each $x\in F$, inequality~\eqref{eq:game} gives
\[
                 a_x^\top Bu\le\delta(a_x-u)^\top u<1 .
\]
The left side is a convex combination of the \emph{integers} $W_{xy}$ for $y\in R(F)$. Thus some $W_{xy}\le0$. For this $y$, $x$ wins at most $3m/4$ comparisons, as required. Set $R(\varnothing)=\varnothing$.
\end{proof}

\par\ifdim\pagetotal>.82\textheight\newpage\fi
\lead{Which cells to compare}
Using an order for every cell could cost $2^n$ lists. Instead, we will compare lists on short tuples of cells. The tuples must be fixed \emph{before} we know which initial segments and which distribution Lemma~\ref{lem:short} will give us. This is the reason for the order of the quantifiers in the following lemma.

\begin{lemma}[Sampling cells]\label{lem:sample}
For $|T|\le k^5$, cell probabilities $p$, and a set of words $\ZZ$ satisfying~\eqref{eq:words}, there is a family $\QQ$ of at most $2^{O(v\lambda)}$ tuples of cell indices, each of length $m=O(vD)$, with the following property.

For every distribution $\nu$ on the rows with cell probabilities $p$ and every set $I$ of cells of probability greater than $1/16$, there are a tuple $(i_1,\ldots,i_m)\in\QQ$ and rows $g_j\in C_{i_j}$ such that
\begin{gather}
        |\{j:i_j\in I\}|>m/32,\label{eq:many}\\
        m_\nu(x,z)\le 3\eta
          \quad\Longrightarrow\quad
          \frac1m\sum_{j=1}^m m_{g_j}(x,z)\le \rho/256
                    \quad (x\in X,\ z\in\ZZ).\label{eq:rare}
\end{gather}
All the $g_j$ may be chosen in the support of $\nu$.
\end{lemma}

For the qualitative result one fixed tuple would suffice. Approximate $p$ by the frequencies of $N=\lceil n/\eta\rceil$ indices, rounding $Np_i$ down and distributing the remaining places in order of decreasing fractional part. The total variation error is at most $\eta$, and no cell of probability zero is used. Repeat each index $vk$ times. In these positions use rows approximating the conditional distribution in that cell to within $\eta$ on every column, as in the beginning of Section~\ref{sec:sampling}. The fraction of indices in $I$ is at least $p(I)-\eta$, and the mismatch in~\eqref{eq:rare} is at most $3\eta+2\eta$. This already gives a length bounded in terms of $d$, since $n\le(1+k^5)^d$. The difficulty is that the length enters exponentially in Lemma~\ref{lem:orders}.

\begin{proof}[Proof of Lemma~\ref{lem:segments} assuming Lemma~\ref{lem:sample}]
Fix $\QQ$ as a function of $T,p,\ZZ$, independently of $\AAc$. For each $Q=(i_1,\ldots,i_m)\in\QQ$ and each nonempty $J\subseteq[m]$, order the lists in $\AAc^k$ by the $|J|$ scores $r_{i_j}(L)$, $j\in J$, breaking ties in a fixed way. These orders are restrictions of orders on the fixed universe $(X\times\ZZ)^k$. Apply Lemma~\ref{lem:orders} to select lists and mark every pair occurring in them. In total at most
\[
                     k\,|\QQ|\,2^{2m}=2^{O(v\lambda)}
\]
pairs are marked. Let $\PP$ be their set. Deleting unmarked pairs can only remove lists, and all the selected lists survive. Thus $\PP$ is preserved.

If $\AAc$ is empty take $A$ empty. Otherwise $\PP$ is nonempty, and we take the first $A\in\PP^{k^2}$ for which the conclusion of Lemma~\ref{lem:short} holds. This choice depends only on $\PP$ and the fixed data. Fix a corresponding $\nu$.

Suppose a list $L\in\AAc^k$ violates the desired conclusion. The set $I$ of indices with $r_i(L)>|P_i(A)|$ has probability greater than $1/16$. Apply Lemma~\ref{lem:sample} to $\nu,I$, and let $J$ consist of the positions of the resulting tuple with $i_j\in I$. By~\eqref{eq:many}, $|J|>m/32$. The selection for this tuple and this $J$ gives a single retained list $L'$ such that
\[
             r_{i_j}(L')\ge r_{i_j}(L)>|P_{i_j}(A)|
\]
on at least $|J|/4$ of these positions. At each such position the row $g_j$ belongs to the initial segment, so it misses more than a $\rho$ fraction of $L'$. Averaging over positions and entries of $L'$, some pair of $L'$ is missed by more than a $\rho/128$ fraction of the rows $g_j$. But every pair of $L'$ belongs to $\PP$ and hence satisfies~\eqref{eq:pool}, contradicting~\eqref{eq:rare}.
\end{proof}

\par\ifdim\pagetotal>.85\textheight\newpage\fi
\subsection{Sampling the Cells}\label{sec:sampling}

It remains to prove Lemma~\ref{lem:sample}. We first give a short argument that yields the somewhat weaker bound $2^{O(vd\log(2d))}$ on the size of the scheme. The rest of the proof saves the factor of $\log(2d)$ in the exponent in the worst case.

For a given $\nu$, replace its conditional distribution in each cell of positive probability by a list of
\[
                                  s=vk
\]
rows from its support, allowing repetitions. By~\eqref{eq:vc} applied to the dual class, the list can be chosen so that at every point the fraction of ones differs from the conditional probability of a one by at most $\eta$. Indeed $s\eta^2=vD^4$ and $\log(1+s)=O(D)$. Fill cells of probability zero arbitrarily. Write $h_{it}$ for row $t$ of the list in $C_i$ and put
\[
           f_i(x,z)=\frac1s\sum_{t=1}^s\ind\{h_{it}(x)\ne z_i\}.
\]
Thus $m_\nu(x,z)\le3\eta$ implies $p\cdot f(x,z)\le4\eta$. The lists are used to prove existence. They are unknown at the time the family $\QQ$ is chosen.

\lead{A fixed distribution on the cells}
Let $q$ be any distribution supported on $N$ of the cells of positive $p$-probability. Draw a pair $(i,t)$ by sampling $i$ according to $q$ and $t$ uniformly in $[s]$. We use $m=\lceil C_1vD\rceil$ independent draws, where $C_1$ is a sufficiently large absolute constant. For any fixed lists and any $I$ with $q(I)>1/20$, we claim that with probability at least $1/2$ more than $m/32$ draws have $i\in I$, and simultaneously
\begin{equation}\label{eq:qrare}
 q\cdot f(x,z)\le 10\eta
 \quad\Longrightarrow\quad
 \frac1m\sum_{j=1}^m\ind\{h_{i_jt_j}(x)\ne z_{i_j}\}\le\rho/256
       \qquad(x\in X,\ z\in\ZZ).
\end{equation}
Hoeffding's inequality gives the first assertion with failure probability at most $1/4$. For the second it matters that the true mean in~\eqref{eq:qrare} is much smaller than the allowed empirical mean.

Put $\theta=\rho/256$ and $b=D^3$. Call the event that some test in~\eqref{eq:qrare} violates the implication a failure. In case of failure, fix one offending test using only the first $m$ draws. On $bm$ further independent draws, this test has at most $m\theta$ ones with conditional probability at least $1/2$, by Markov's inequality and $10b\eta\le\theta/2$.

Thus the failure probability is at most twice the probability that \emph{some} test has more than $m\theta$ ones in the first sample and at most $m\theta$ in the second. To bound the latter probability, condition on the unordered collection of all $(b+1)m$ draws, with multiplicities, and randomly permute them. A test witnessing both events must have $a>m\theta$ ones in total, with at least half of them in the first $m$ positions. For a fixed binary string with $a$ ones the probability of this is at most
\[
                 2^a(b+1)^{-a/2}\le D^{-a},
\]
by specifying $\lceil a/2\rceil$ of the ones. For fixed $z$, the strings are dual traces with prescribed bits flipped. Hence the failure probability is at most
\[
      2\max\{1,|\ZZ|\}
          \left(\frac{\mathrm e(b+1)m}{v}\right)^v D^{-m\theta}
          \le \frac14 .
\]
Indeed the logarithm of the prefactor is $O(v(\log D+\log C_1))$ by~\eqref{eq:words}, whereas $m\theta\log D\ge(C_1/256)v\log D$. This proves the claim.

\par\ifdim\pagetotal>.83\textheight\newpage\fi
\lead{One family for all choices of rows}
On the $Ns$ positions of the lists in the support of $q$, the columns of the table give at most $(1+Ns)^v$ distinct binary words. Knowing this set of words and $I$ suffices to check success of any sequence of draws. We do not need to know which point gives which word. The set of words can be specified by listing them in order and padding with repetitions. Thus at most
\begin{equation}\label{eq:description}
                         n+Ns(1+Ns)^v
\end{equation}
bits suffice to describe everything relevant to this check.

We will use the following elementary observation twice. If each of at most $2^b$ possible inputs is served by a random choice with probability at least $1/2$, some $b+1$ fixed choices serve all inputs, by independent repetition and a union bound. Applying this observation to~\eqref{eq:description}, we fix a family of sequences of draws working for all lists and sets $I$ as above. We retain only the cell indices of each sequence in the family. The second coordinates of the successful sequence specify the rows required in Lemma~\ref{lem:sample}.

Taking $q=p$ already proves the lemma with a family of size $2^{O(vd\log(2d))}$, since $n\le(1+k^5)^d$. This would give the same bound on the size of the compression scheme. We have thus obtained stable compression of size $2^{O(d2^d\log(2d))}$. The extra logarithm comes from counting columns on $Ns$ positions when $N$ is as large as $n$.

\subsection{Reducing the Number of Cells}
To obtain~\eqref{eq:dual}, it suffices to find a family of at most $2^{O(v\lambda)}$ distributions $q$, each supported on at most $2^{O(\lambda)}$ cells of positive $p$-probability, with the following property. For every choice of the lists and of $I$, some $q$ in the family satisfies
\begin{equation}\label{eq:sparse}
       |q(I)-p(I)|\le 2\eta,\qquad
       |(q-p)\cdot f(x,z)|\le4\eta
                  \quad(x\in X,\ z\in\ZZ).
\end{equation}
Indeed, for such a $q$, $p(I)>1/16$ implies $q(I)>1/20$, and $p\cdot f(x,z)\le4\eta$ implies $q\cdot f(x,z)\le8\eta$. Since $\log s=O(\lambda)$ and $\log(2n)=O(v\lambda)$, the quantity in~\eqref{eq:description} is now at most $2^{O(v\lambda)}$. Taking the union over the family of $q$'s will prove Lemma~\ref{lem:sample}.

How can we decrease the support before we know the lists? Sampling cells from $p$ would work for any given lists, but the preceding argument for covering all lists would again count columns on all $ns$ entries. We shall instead sample whole groups of cells. It will suffice to describe a few representative columns, provided each column agrees with its representative on almost all positions of \emph{each} group. This approximation survives every choice of groups.

A group is a tuple of $g$ cell indices, possibly repeated. For given lists of rows, each column $x$ gives the $s$-bit word $(h_{it}(x))_{t=1}^s$ at each occurrence of index $i$. Its distance from another column in a group is the fraction of the $g$ positions at which the two $s$-bit words differ. Take the maximum over the groups as the distance between columns.

\begin{lemma}[Grouping the cells]\label{lem:groups}
There are at most $2n$ groups of a common length $g=2^{O(\lambda)}$ and a distribution on them, depending only on the cells and $p$, with the following properties.
\begin{enumerate}
\item[\textup{(i)}] All indices used have positive $p$-probability. Drawing a group and then a uniform position in it gives a distribution $p'$ at total variation distance at most $\eta$ from $p$.
\item[\textup{(ii)}] For every choice of the lists of $s$ rows per cell, every family of columns at pairwise distance at least $\eta$ has size at most $2^{O(v\lambda)}$.
\end{enumerate}
\end{lemma}

\par\ifdim\pagetotal>.82\textheight\newpage\fi
\begin{proof}[Proof of Lemma~\ref{lem:sample} assuming Lemma~\ref{lem:groups}]
Fix the groups. For given lists, take a maximal family of columns at pairwise distance at least $\eta$. Each column is within $\eta$ of one of these representatives in every group. Replacing a column by its representative changes the group average of $f_i(x,z)$ by at most $\eta$, for every $z$.

Sample $vk$ groups independently and let $q$ be the frequency distribution of the concatenated indices. By Hoeffding's inequality, with probability at least $1/2$ the averages under $q$ and $p'$ differ by at most $\eta$ for the indicator of $I$ and for every representative and every $z$. Indeed, $vk\eta^2=vD^4$ dominates even the crude bound $O(vD^2)$ on the logarithm of the number of tests, obtained from~\eqref{eq:words} and the dual trace count $(1+2ngs)^v$. Here $\log g=O(D^2)$ with an absolute constant by the choice of $g$ below. For any other column the two replacements cost at most $2\eta$ more. Replacing $p'$ by $p$ costs at most $\eta$. This gives~\eqref{eq:sparse}.

A description of the tests just used consists of $I$ and the binary arrays of the representative columns on all the groups. Each array has at most $2ngs$ bits. Padding the list of arrays as before, a description needs at most $n+2ngs\cdot 2^{O(v\lambda)}=2^{O(v\lambda)}$ bits. The same independent repetition argument now gives a fixed family of at most $2^{O(v\lambda)}$ choices of $q$ covering all descriptions. Each $q$ has support of size at most $vkg=2^{O(\lambda)}$, as required.
\end{proof}

\subsection{Grouping the Cells}\label{sec:groups}

We prove Lemma~\ref{lem:groups}. Recall that the cells are distinguished by their traces on $T$. Each cell can therefore be identified with a different binary word on $T$. A set of cells shatters $J\subseteq T$ if their words realize every labeling of $J$.

Suppose a set of rows realizes every labeling of $J\subseteq T$, where $|J|=r$. Call such a set a \emph{block of type $J$}. A column constant on the block tells us its bit without costing us any of the freedom to prescribe the bits on $J$. In particular, if $t$ columns are constant on each of several blocks of this type and realize all $2^t$ patterns across the blocks, then $t+r\le d$. We shall distinguish columns by finding blocks on which they are constant and opposite. We choose $r$ large enough to make $2^{d-r}$ small compared with $v$.

Put
\[
   r=\left\lceil(d-\log v)_++30\log D\right\rceil,\qquad
   K=(1+|T|)^r,\qquad u=\eta/4,\qquad \omega=\frac{u}{8K^2}.
\]
We have $\log(1/\omega)=O(r\log D)=O(\lambda)$, since $\log^2D=O(d)$ for the fixed absolute constant $C$. We first show how to use the same small collection of sets $J$ for many comparisons.

\begin{claim}\label{cl:common}
Let $q$ be a probability distribution on the cells with every atom of mass at most $\omega$. There is a distribution $\sigma$ on the $r$-element subsets of $T$ such that, for every set $E$ of cells of $q$-probability at least $u$,
\[
                  \Pr_{J\sim\sigma}\{E\text{ shatters }J\}\ge u^2 .
\]
\end{claim}

\begin{proof}
By minimax it suffices, given any distribution on such sets $E$, to find a single $J$ shattered with probability at least $u^2$. Take
\[
                      a=\left\lceil\frac{\log(2K)}{\log(1/u)}\right\rceil
\]
independent sets from this distribution. By Jensen's inequality the expected $q$-probability of their intersection is
$\sum_i q_i\Pr\{i\in E\}^a\ge u^a$. With probability at least $u^a/2$ the intersection therefore has mass at least $u^a/2$. Since $u^a\ge u/(2K)$, it then contains at least $2K$ cells. Their distinct words shatter an $r$-set, by the Sauer--Shelah--Perles lemma.

Write $s_J$ for the probability that a single $E$ shatters $J$. If the intersection shatters $J$, all $a$ sets shatter it. Consequently
\[
                \sum_{|J|=r}s_J^a\ge u^a/2 .
\]
There are at most $K$ terms, so some $s_J\ge u/(2K)^{1/a}\ge u^2$.
\end{proof}

\par\ifdim\pagetotal>.90\textheight\newpage\fi
\lead{Construction of the groups}
Call a cell heavy if $p_i>\eta\omega$, and light otherwise. Each heavy cell gets a group consisting of $g$ repetitions of its index, with probability $p_i$. If the light cells have total probability less than $\eta$, discard them and normalize the heavy probabilities. Otherwise let $q$ be $p$ conditioned on the light cells. Its largest atom is at most $\omega$, so Claim~\ref{cl:common} applies. In this case $r\le d$ and $r\le |T|$, as the claim applied to the entire support shows.

We want every light group to have the following property. Any set of at least $\eta g/2$ of its positions gives a collection of cells that shatters $J\sim\sigma$ with probability at least $u^2$. To achieve this, consider sets of cells specified as follows. For each $r$-set $J$ in $T$ we may forbid one of the $2^r$ words on $J$, or impose no restriction. Keep the cells obeying all the restrictions. There are at most $(1+2^r)^K$ such sets.

Draw $g$ indices independently from $q$. Choose $g$ to be the least positive integer such that
\[
                    2(1+2^r)^K\exp(-2gu^2)\le\eta .
\]
This permits $\log g=O(\lambda)$. With probability at least $1-\eta$, the group estimates the $q$-probability of every specified set to within $u$. Call such a group good. Fix at least $\eta g/2$ positions in a good group. For each $J$ that their cells fail to shatter, forbid one missing word on $J$. Impose no other restrictions. The resulting set contains all the chosen cells and shatters exactly the same $r$-sets as they do. It has $q$-probability at least $\eta/2-u=u$. Claim~\ref{cl:common} proves the required property.

The expected frequency vector of the random group is $q$. Conditioning on being good changes this expectation by at most $\eta$ in total variation, since the original expectation is a mixture in which the good groups have weight at least $1-\eta$. By Carath\'eodory's theorem the conditional expectation is a convex combination of the frequency vectors of at most $n$ good groups. Use these groups and give them, in these proportions, the original probability of the light cells. Together with the heavy groups this proves part (i) of Lemma~\ref{lem:groups}. If the light cells were discarded we may take $g=1$.

\subsection{Counting the Columns}\label{sec:packing}

Fix the lists of $s$ rows in the cells. Let $\FF$ be a family of $M\ge1$ columns at pairwise distance at least $\eta$ for the distance defined before Lemma~\ref{lem:groups}. Write $B=2n+2$, so that there are fewer than $B$ groups. The restriction of a column to one group is a word of $gs$ bits. On the entire collection of groups the ordinary dual trace bound gives
\[
                        \log M\le v\log(1+Bgs)=O(vD^2).
\]
We use this preliminary estimate to reduce the number of comparisons needed in each group.

\lead{Recording infrequent words}
To describe a column $x\in\FF$, begin with all of $\FF$. If in some group the word of $x$ occurs in less than a $B^{-4}$ fraction of the remaining columns, record the group and that word. Restrict the remaining columns to those with the recorded word in the group and continue. Stop when no such group exists. Each record reduces the number of possibilities by a factor of at least $B^4$, so the number of records is at most $j_0=\lfloor\log M/(4\log B)\rfloor$.

For any fixed sequence of $j$ groups, all the recorded bits come from a \emph{single} column on $jgs$ rows. Thus the number of possible sequences of records is at most
\begin{equation}\label{eq:record}
            \sum_{j=0}^{j_0} B^j(1+jgs)^v
                       \le M^{1/4}2^{O(v\lambda)} .
\end{equation}
Here $j_0=O(vD^2)$ and $\log(2+j_0gs)=O(\lambda)$.

Fix a sequence of records. It determines the family remaining after the indicated restrictions. In each group, the columns that stop here use at most $B^4$ words, since each has frequency at least $B^{-4}$ in that remaining family. Fix also the bits of the column on the lists of all heavy cells. There are at most $1/(\eta\omega)$ such cells, so this adds at most $(1+s/(\eta\omega))^v=2^{O(v\lambda)}$ choices. It remains to count the columns that stop here and agree on these heavy cells.

\lead{Distinguishing two columns}
Consider a light group and two of its possible words at distance at least $\eta$ in this group. After interchanging the two words if necessary, at least $\eta g/2$ positions have a bit at which the first word is zero and the second is one. By the property of good groups, the corresponding cells shatter $J\sim\sigma$ with probability at least $u^2$.

There are at most $B^9$ choices of a group and two words. This is where recording the infrequent words pays off. The number of comparisons now depends on the number of groups, even if the family of columns is much larger. By independent sampling from $\sigma$ and a union bound, a list of
\[
                             b=O(\eta^{-2}\log B)
\]
sets $J$ suffices for all these comparisons. For each comparison take one such $J$. For each binary string on $J$ choose one of the indicated positions having that trace, and at that position choose a row witnessing the difference in the prescribed orientation. Thus we have a set of $2^r$ rows that realizes every word on $J$, on which one column is identically zero and the other identically one. This is a block of type $J$. We keep $J$ as part of the specification of the block.

There are at most $B^9$ blocks. Each column gives a partial binary word on the blocks. Its value on a block is the common bit if it is constant on the block, and is left undefined otherwise. Every two distinct columns now under consideration give opposite defined bits on some block, since they agree in the heavy groups and have distance at least $\eta$. If no comparison was needed, at most one column remains.

\lead{The dimension of the partial words}
Say that a set of blocks is shattered if every binary labeling occurs with all its bits defined. Fewer than $2^{d-r+1}$ blocks of any one type $J$ can be shattered. Otherwise index $2^{d-r+1}$ of them by the binary strings of length $d-r+1$. For each bit of the index, take a column that reads this bit constantly throughout each block. The resulting $d-r+1$ points, together with $J$, are shattered by $\HH$. The new points are distinct since they read different bits, and none belongs to $J$ since each is constant on every block of this type. The desired bits on the new points specify a block, and within that block we may prescribe all the bits on $J$. This contradicts $\VC(\HH)\le d$. Partitioning any shattered collection of blocks according to type, its size is therefore at most
\[
                                 b\,2^{d-r+1}.
\]

\par\ifdim\pagetotal>.83\textheight\newpage\fi
\lead{Finishing the count}
We use the following form of the counting lemma for partial concept classes~\cite[Theorem~12]{AHHM}. On $N$ coordinates, a family of partial words in which every two words have opposite defined bits somewhere, and which shatters at most $w$ coordinates at a time, has log cardinality $O(w\log^2(2N))$. Here is a short proof.

Start with all the words. As a potential, use the number of coordinate sets shattered by the remaining words, initially at most $(1+N)^w$. At each coordinate consider the two subfamilies fixing opposite defined bits. The sum of their potentials is at most the current potential. Indeed, every set shattered in either subfamily is shattered in the family, and a set shattered in both can also be enlarged by the coordinate in question. Predict at each coordinate the bit with larger potential, resolving ties in a fixed way. To specify a word, record a coordinate where its defined bit differs from the prediction and restrict to that bit. With each record the potential falls by at least half. If no such coordinate exists, the word is uniquely specified, since two words agreeing with every prediction wherever defined could not conflict. At most $w\log(1+N)$ coordinates are recorded, each at a cost of $O(\log(2N))$ bits, proving the bound.

It follows that the logarithm of the number of remaining columns is at most
\[
        O\bigl(2^{d-r}\eta^{-2}\log^3 B\bigr)
                   =O\bigl(2^{d-r}D^{18}\bigr)=O(v).
\]
Indeed $\log B=O(D\log D)$, $\eta=D^{-6}$, and $2^{d-r}\le vD^{-30}$. Together with~\eqref{eq:record} and the count for heavy cells, this shows that
\[
                              M\le M^{1/4}2^{O(v\lambda)} .
\]
Thus $M\le 2^{O(v\lambda)}$, proving Lemma~\ref{lem:groups} and completing the proof of Theorem~\ref{thm:main}.\hfill$\square$

\par\bigskip\noindent\textbf{How short can the tuples be?}\enspace
Lemma~\ref{lem:sample} uses tuples of length $O(vD)$. This is sharp in the worst case, even if we know $\nu$ in advance and have just one word to consider.

Let $d\ge2$, $b=2^{d-1}$ and $n=bD^6$. Take as points all subsets $J$ of $[n]$ of size at most $b$, and as concepts the $n$ functions
\[
                              h_i(J)=\ind\{i\in J\}.
\]
The dual VC dimension is $b$. The VC dimension is $d$. Indeed, on $2^d$ indices we can read the $d$ bits of the index, each with a set of size $b$. On the other hand, each point in a shattered set of size $d+1$ would have to be positive on at least $2^d$ concepts.

Partition $[n]$ into $D^6$ blocks of size $b$. In each block take the block itself and the $d-1$ subsets reading the bits of the index within the block. These $dD^6\le k^5$ points distinguish all rows, so the cells are singletons. Give them equal probabilities and take $\ZZ=\{0^n\}$. At every point the mismatch probability is at most $b/n=\eta$.

Now take any tuple of $m$ indices. The set $J$ of the $b$ most frequent indices accounts for at least a $\min\{1,b/m\}$ fraction of the tuple. Applying~\eqref{eq:rare} at this very point $J$ gives
\[
                   \min\{1,b/m\}\le\frac{1}{256D},
                   \qquad\text{so}\qquad m\ge256Db .
\]
Yet this class has a stable scheme of size at most $d$. Predict zero until the first positive example. There are then at most $b$ possible indices left, and predicting by majority among the remaining indices halves their number on every mistake. The online construction in Section~\ref{sec:related} now gives the scheme. The lower bound concerns the sampling step alone. Whether stable compression itself ever requires more than $2^{\mathrm{poly}(d)}$ examples remains open.

\clearpage
\pdfbookmark[1]{Acknowledgments}{acknowledgments}
\section*{Acknowledgments}

Steve Hanneke's work was supported by the United States--Israel Binational Science Foundation (BSF) under grant no.~2024243.

\pdfbookmark[1]{AI Disclosure}{disclosure}
\section*{AI Disclosure}

The proof was obtained and simplified using ChatGPT 6.3 Astra. The manuscript was subsequently written also using ChatGPT 6.3 Astra. The authors take full responsibility for all content in the paper.

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}